\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,xcolor}
\definecolor{crossblue}{RGB}{24,70,146}
\definecolor{citegreen}{RGB}{0,104,74}
\definecolor{urlpurple}{RGB}{117,40,145}
\usepackage[colorlinks,linkcolor=crossblue,citecolor=citegreen,
 urlcolor=urlpurple,breaklinks=true,pdfauthor={twinheterodox},
 pdftitle={Rational relations among Lambert sums over primes and semiprimes}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\E}{\mathbb E}
\newcommand{\Pset}{\mathcal P}
\newcommand{\Nset}{\mathcal N}
\newcommand{\Aset}{\mathcal A}
\newcommand{\Bset}{\mathcal B}
\newcommand{\dist}[1]{\left\|#1\right\|}
\newcommand{\wt}{\operatorname{wt}}
\title{Rational relations among Lambert sums\\over primes and semiprimes}
\author{twinheterodox\\{\small Prepared with Codex}}
\date{}
\begin{document}
\maketitle
\vspace{-1.5em}

\begin{abstract}
Fix an integer \(b\ge2\). We prove that two sums of \(1/(b^n-1)\) over
sets of primes and semiprimes differ by a rational number exactly when
the sets differ in finitely many places. More generally, we prove that
a Lambert sum with bounded integer coefficients on these exponents is
rational exactly when only finitely many coefficients are nonzero.
For odd primes \(p<q\), separate the terms with \(n=pq\) according
as \(p\) is a square or a nonsquare modulo \(q\). We prove that the
two sums and \(1\) are linearly independent over \(\Q\).
\end{abstract}

\section{Can the difference be rational?}

For each pair of odd primes \(p<q\), put \(1/(2^{pq}-1)\) in one of
two sums. Put it in \(A\) if \(p\) is a square modulo \(q\), and in
\(B\) otherwise. For example, \(5\equiv11^2\pmod{29}\), whereas no
square is \(5\) modulo \(13\). Thus \(A\) contains the term for
\(5\cdot29\) and \(B\) the term for \(5\cdot13\).

Our earlier theorem on arbitrary selections of prime pairs
\cite[Theorem~1]{pairs} shows that \(A\), \(B\) and \(A+B\) are
irrational. Could \(A-B\) be rational? Two irrational numbers can have
an irrational sum and still differ by an integer. Take \(\sqrt2\) and
\(1+\sqrt2\), for instance. We prove that \(1,A,B\) are linearly independent over \(\Q\), even if we replace this rule by
\emph{any} partition of the pairs into two infinite sets.

A semiprime is a product of two primes, possibly equal. Write
\(\Pset\) for the primes and
\[
 \Nset=\Pset\ \cup\ \{pq:p,q\in\Pset,\ p\le q\}.
\]
For an integer \(b\ge2\) and \(E,F\subseteq\Nset\), put
\(S_b(E)=\sum_{n\in E}1/(b^n-1)\). Consider, for example,
\(2S_b(E)-3S_b(F)\). An exponent common to both sets has coefficient
\(-1\), while an exponent in just one set has coefficient \(2\) or
\(-3\). In general, after clearing denominators in any finite rational
combination, we obtain bounded integer coefficients. We can decide
rationality by inspecting these coefficients alone.

\begin{theorem}\label{thm:main}
Let \(b\ge2\) be an integer. For every bounded family of integers
\((a_n)_{n\in\Nset}\),
\[
 \sum_{n\in\Nset}\frac{a_n}{b^n-1}\in\Q
 \quad\Longleftrightarrow\quad
 a_n=0\ \text{for all sufficiently large }n .
\]
\end{theorem}

\begin{corollary}\label{cor:sets}
For \(E,F\subseteq\Nset\), the difference \(S_b(E)-S_b(F)\) is rational
if and only if the symmetric difference \(E\triangle F\) is finite.
For any family of infinite subsets of \(\Nset\) with pairwise finite
intersections, their sums and \(1\) are linearly independent over \(\Q\).
\end{corollary}
\begin{proof}
The coefficients of the difference are nonzero precisely on
\(E\triangle F\). In a finite linear combination with a nonzero
integer multiplier on \(S_b(E)\), infinitely many members of \(E\)
belong to none of the other sets in the combination. Their coefficients
all equal that multiplier. Apply Theorem~\ref{thm:main}.
\end{proof}

\begin{corollary}\label{cor:qr}
In the opening example one may use any integer base \(b\ge2\).
The two sums and \(1\) remain linearly independent over \(\Q\) even
if we require both primes to be \(1\) modulo \(4\).
\end{corollary}
\begin{proof}
Keep \(p=5\). By quadratic reciprocity, \(5\) is a square modulo \(q\)
if and only if \(q\) is a square modulo \(5\), for odd primes \(q>5\).
The classes \(9\) and \(13\) modulo \(20\) therefore give squares and
nonsquares respectively, with \(q\equiv1\pmod4\) in both classes.
Each contains infinitely many primes by Dirichlet's theorem.
Apply Corollary~\ref{cor:sets} to the two disjoint sets of exponents.
\end{proof}

\subsection{What the signs change}

Our unit-coefficient theorem \cite[Theorem~1]{three} allows up to
three prime factors counted with multiplicity. It gives irrationality
for every infinite \(E\subseteq\Nset\), but taking a difference
introduces coefficients of both signs. For primes and prime squares
together, Jha's theorem \cite[Theorem~1.1]{jha} gives the signed
criterion, since \(\sum_p |a_{p^2}|/p^2<\infty\). It does not include
products of distinct primes.

Could our ordered-prime theorem \cite[Theorem~2]{ordered} account
for the signs in \(A-B\)? For \(p<q\) it allows a coefficient
depending on the ordered pair of colors of \(p,q\), using finitely
many colors. It also allows bounded integer corrections on a
\emph{locally finite} set of pairs, meaning that each prime belongs
to only finitely many exceptional pairs.

Choose distinct primes \(p,p'\equiv1\pmod4\) of the same color,
counting uncolored primes as one more class. For every sufficiently
large prime \(q\), the ordered colors give \(pq\) and \(p'q\) the
same coefficient, and neither pair is exceptional. Yet we can require
\(q\equiv1\pmod{4p}\) and \(q\) to lie in a fixed nonsquare class
modulo \(p'\). The Chinese remainder theorem gives a reduced class
modulo \(4pp'\), so Dirichlet's theorem gives infinitely many such
primes \(q\). By quadratic reciprocity \(p\) is a square modulo \(q\)
and \(p'\) is not. Thus even with the permitted corrections the
color rule cannot give the coefficients of \(A-B\).

For signed sums our sparse criterion \cite[Theorem~1]{sparse} applies
if \(\sum_n |a_n|/n<\infty\). Ringer's more general criterion
\cite[Theorem~9.6, (9.2)]{ringer} asks that a moment of order \(0<\alpha\le1\) of
\(\sum_{n\mid m,\,n>R}|a_n|\), averaged over \(m\le X\), tend to zero
as \(R\to\infty\), uniformly in \(X\). Neither hypothesis holds for
\(A-B\). Indeed, retain just \(5q\) with \(q>\max(5,R)\). For any
finite set \(Q\) of these primes \(q\), the density of multiples of
\(5\) divisible by at least one \(q\in Q\) among all integers is
\[
 \frac15\left(1-\prod_{q\in Q}(1-1/q)\right).
\]
On these integers the divisor sum is at least one. As \(Q\) grows
the product tends to zero by divergence of the sum of reciprocals
of the primes.

The proof uses the integer tails of Tao and Ter\"av\"ainen
\cite[\S\S5.1--5.2]{tt} and the two families of prime progressions
in our unsigned pair argument \cite[\S\S3--4]{pairs}. We explain
below why the same tests can accommodate signs, primes and squares.
The main new issue is to choose a set of prime divisors giving a
large \emph{net} contribution, even if every pair across two sets
contributes \(+1\) and every pair within either set contributes
\(-1\). We start with that issue.

\section{How to prescribe a large signed contribution}\label{sec:marks}

Suppose that infinitely many \(a_n\) are nonzero. If only finitely
many primes \(p\) have \((a_p,a_{p^2})\ne(0,0)\), first set their
prime and square coefficients to zero. This changes the sum by a rational number.
Fix an integer \(C\ge1\) bounding all \(|a_n|\). The sum in
Theorem~\ref{thm:main} has the absolutely convergent expansion
\[
 S=\sum_{y\ge1}b^{-y}F(y),\qquad
 F(y)=\sum_{p\mid y}a_p+\sum_{p^2\mid y}a_{p^2}
        +\sum_{\substack{p<q\\pq\mid y}}a_{pq},
\]
where \(p,q\) always denote primes. With \(\omega(y)\) the number of
distinct prime divisors, even the sum of absolute weights is at most
\(2C(1+\omega(y))^2\ll_C(1+\log y)^2\).

Suppose for a contradiction that \(LS\) is an integer for some fixed
positive integer \(L\). Then for every integer \(m\ge0\),
\begin{equation}\label{eq:tail}
 T(m)=L\sum_{k\ge1}b^{-k}F(m+k)
     =b^m LS-L\sum_{y=1}^m b^{m-y}F(y)\in\Z .
\end{equation}
We call \(k\) the depth in this tail. At a large depth \(\kappa\),
we would like to prescribe prime divisors of \(m+\kappa\) whose
contribution has absolute value close to
\[
 M=\frac{b^\kappa}{2L}.
\]
Either sign gives nearly a half-integer after multiplication by
\(Lb^{-\kappa}\). We will compare \(D\) integer tests, each with one
position where we can switch this contribution on or off. For these
switches we need disjoint sets of primes, apart from a possible
common prime.

\subsection{The graph of the nonzero pair coefficients}

Join distinct primes \(p,q\) by an edge of weight \(a_{pq}\) whenever
\(a_{pq}\ne0\). Call the primes we prescribe \emph{marks}. Assign each
mark \(p\) an exponent \(\nu_p\) of one or two. For a finite set
\(U\) of marks put \(\wt(U)=F(\prod_{p\in U}p^{\nu_p})\).
In particular \(\wt(\varnothing)=0\).

As in \cite[\S5]{pairs}, a \(K_{r,r}\) consists of two disjoint
sets of \(r\) vertices each with all edges between them present.
Edges within the sets are allowed. An infinite star explains the
common mark. Every edge needs the center, however many disjoint sets
of leaves we use. If only edge weights remain and some \(K_{r,r}\)
is absent, reserve a vertex \(c\) of infinite degree if one exists.
In that case put \(U_0=\{c\}\) with exponent one. Otherwise put
\(U_0=\varnothing\). Either way \(\wt(U_0)=0\).

An extra prime adjacent to about \(M\) marks could
cancel the half-integer. With \(O(\sqrt M)\) neighbors its edges
change the tail by only \(O(Lb^{-\kappa}\sqrt M)=O(b^{-\kappa/2})\).
We will keep primes with too many neighbors away from the positions
where we prescribe the half-integers.

Why two bounds on these exceptional primes? If we track \(N\)
positions, one congruence can keep a prime larger than \(N\) away
from all of them. Smaller primes may still divide the arguments at
the other positions, so we need their number bounded independently
of \(D\). Farther out in the tail any exceptional prime can recur.
There the geometric decay lets us count them all, provided their
total number grows at most polynomially in \(DM\).

\begin{lemma}\label{lem:marks}
Let \(M\ge1\), let \(D,N\) be positive integers and prescribe a cutoff
larger than \(N\) and any common mark. There exist disjoint sets
\(U_1,\ldots,U_D\) of marks above the cutoff with prescribed powers
in \(\{1,2\}\) such that, writing \(U=\bigcup_{i=0}^D U_i\),
\[
 |U_i|\ll M,\qquad
 e_i=\wt(U_0\cup U_i),\qquad
 \bigl||e_i|-M\bigr|\ll\sqrt M \quad(1\le i\le D).
\]
There is a set \(\Bset\) of primes outside \(U\) such that
\begin{enumerate}
\item every prime outside \(U\cup\Bset\) has \(O(\sqrt M)\)
neighbors in each \(U_0\cup U_i\),
\item only \(O(1)\) members of \(\Bset\) are at most \(N\), and
\(\log(2+|\Bset|)\ll\log(2+DM)\).
\end{enumerate}
The constants may depend on \(C\) and the graph alone.
\end{lemma}

\begin{proof}
\emph{Arbitrarily large complete bipartite graphs.}
With \(m\) vertices on either side, cross weights \(+1\) and internal
weights \(-1\), the weight of the whole set, ignoring vertex weights,
is only \(m^2-2\binom m2=m\). Yet either side by itself has weight
\(-\binom m2\). In general we can always use one of the two sides or
their union.

Take \(m=\lceil\sqrt{3M}\rceil\). Find two sets \(P,Q\) of \(m\)
new primes each with all cross weights equal to the same
\(\gamma\ne0\). To see this, deleting finitely many primes still leaves
arbitrarily large complete bipartite graphs. Keep \(2Cm\) vertices on
the left. On a sufficiently large right side, \(m\) vertices have
identical vectors of weights to these left vertices, since there are at
most \((2C)^{2Cm}\) vectors. Some entry value occurs at least \(m\)
times in the common vector. Use those left vertices.

Give all primes exponent one. Even with the vertex weights included,
\begin{equation}\label{eq:net}
 \wt(P\cup Q)-\wt(P)-\wt(Q)=\gamma m^2 .
\end{equation}
At least one of the three weights has absolute value at least \(M\).
Add the vertices of that set in any order. Stop when the absolute
weight first reaches \(M\). The last vertex changes the weight by at
most \(2Cm\), counting its own coefficient and all its incident
edges to previous vertices. This gives \(U_i\) with at most \(2m\)
members, regardless of any earlier changes of sign. Repeat with fresh
vertices. We may take \(\Bset=\varnothing\).

\smallskip
\noindent\emph{A missing \(K_{r,r}\).}
Fix \(r\ge2\) for which this graph is absent. Now we may need order
\(M\) marks in a single set. To control the effect of an extra prime,
we will exclude every outside prime adjacent to at least \(r\) marks.
We first ensure that only a bounded number of small primes
need exclusion.

We use the following observation twice. Given an infinite pool of
vertices above the cutoff, pass to an infinite subset with the same
neighbors among the primes at most \(N\). There are only finitely
many patterns. The common set has size at most \(r-1\), since \(r\)
common neighbors would give a \(K_{r,r}\). We can further select as
many mutually nonadjacent vertices as we wish. Indeed, whenever a
vertex of the current pool has infinitely many neighbors there, restrict
the pool to those neighbors. The successive chosen vertices form a
clique, so this process must stop before \(2r\) choices. In the
remaining infinite pool every degree is finite, and we can repeatedly
choose a vertex and discard it and its neighbors.

In each of the following cases we make \(D\) groups, each with
\(\lceil M/|a|\rceil\) contributions of one fixed nonzero weight \(a\).
\begin{itemize}
\item If infinitely many \(a_p\) are nonzero, take an infinite pool
with \(a_p=a\) and use mutually nonadjacent vertices of exponent one
as above. Otherwise, if infinitely many \(a_{p^2}\) are nonzero,
take a pool with \(a_p=0,\ a_{p^2}=a\) and do the same with exponent
two. Each group gives \(U_i\).
\item If only edge weights remain and there is a common mark \(c\),
take a pool of neighbors with \(a_{cp}=a\), and use mutually
nonadjacent vertices of exponent one. Each contributes exactly \(a\)
in the presence of \(c\). The prime \(c\) remains present even when
the group is omitted.
\item Otherwise infinitely many edges remain and all degrees are
finite. Choose a weight \(a\) occurring on infinitely many edges.
Discard all vertices up to the cutoff and their neighbors, losing
only finitely many edges. Repeatedly choose an edge of weight \(a\)
and discard its endpoints and their neighbors. Use the endpoints of
each group of edges as \(U_i\), with exponent one. No further edges
join the chosen vertices.
\end{itemize}
Thus \(\bigl||e_i|-M\bigr|\le C\). Take for \(\Bset\) the outside
primes with at least \(r\) neighbors in \(U\). In the first two cases
any such prime at most \(N\) is adjacent to some chosen vertex other
than the possible center, so belongs to the common set of at most
\(r-1\) primes. In the last case there are none. Each \(r\)-subset of
\(U\) has at most \(r-1\) common neighbors outside \(U\), giving
\[
 |\Bset|\le (r-1)\binom{|U|}{r}.
\]
Since \(|U|\ll 1+DM\), this proves both bounds.
\end{proof}

\section{How the early terms can vary}\label{sec:tests}

A half-integer at depth \(\kappa\) does not yet contradict
\eqref{eq:tail}. Prescribing divisors there may change the much
larger terms at earlier depths. Our way around this is to form \(D\)
integer tests, each a signed sum of tails. We arrange that the early
parts of the \(D\) tests together can take only \(\exp(o(D))\)
different values modulo \(1\). At depth \(\kappa\) we can choose
independently in each test whether to insert a half-integer.

Our error estimates will let us make the \emph{average} distance
of the adjusted early parts from the nearest integer arbitrarily
small. Even a test at distance \(1/2\) contributes only \(1/(2D)\)
to the average. To get a contradiction we will choose the switches
so that at least a quarter of the tests stay at distance \(1/4\) or
more, whichever early values occur.

Take
\[
 K=4g,\qquad \kappa=K+1,\qquad H=K^6,\qquad s=12^g.
\]
We let \(g\) tend to infinity. Call depths \(1\) through \(K\)
\emph{early} and depths \(\kappa\) through \(H\) \emph{retained}.
We will use \(s\) tails per test. The point of twelve tails per block
of four depths is that \(s b^{-K}\le(12/16)^g\) even at base two.
This saving pays for the errors at retained depths.

\subsection{The first division leaves a linear sum}

Here is why we need two prime progressions. For a prime \(d\), put
\[
 G_d(y)=\sum_{\substack{p\mid y\\p\ne d}} a_{dp}.
\]
If \(d\) divides \(y\) exactly once, then
\begin{equation}\label{eq:delete}
 F(y/d)=F(y)-a_d-G_d(y).
\end{equation}
For instance, dividing \(3\cdot5^2\cdot7\) by \(3\) removes
\(a_3+a_{15}+a_{21}\), leaving \(a_{25}\) intact. No square
coefficient changes. The first progression will cancel the common
\(F(y)\) in \eqref{eq:delete}. The remaining \(G_d\) can depend
on every other prime divisor. The second progression will make many
tests share the same values of these linear sums.

For a small example use the tails starting at \(x/7\) and
\((x-6)/13\), with \(x\equiv0\pmod{7^2}\) and \(x\equiv6\pmod{13^2}\).
Their arguments at depths one and two are
\[
\begin{array}{c|cc}
 & k=1 & k=2\\ \hline
 x/7+k & (x+7)/7 & (x+14)/7\\
 (x-6)/13+k & (x+7)/13 & (x+20)/13 .
\end{array}
\]
Subtracting at depth one cancels \(F(x+7)\), leaving the two
corrections in \eqref{eq:delete} for each row. At depth two we have
different numerators and can mark one without marking the other.
We need these two properties for \(K\) early depths and all the
retained depths, respectively.

We recall the rows in \cite[Lemma~2]{pairs}, built from the
direction polynomials of Hajdu and Tijdeman \cite[\S2]{ht} with
the four-depth cancellation in \cite[Lemma~4]{powers}.
There are \(s\) triples \((u,v_u,\sigma_u)\) with distinct nonnegative
integer \(u\), integers \(0\le v_u\le Ku\) and signs
\(\sigma_u=\pm1\), including \((0,0,1)\). Write \(e_{u,k}=ku-v_u\).
For each early \(k\) the signs sum to zero among rows with any one
value of \(e_{u,k}\). For each retained \(k\) these values are
distinct. Also \(\log(2+\max u)=O(K\log K)\).

Twice we use the Green--Tao theorem \cite[Theorem~1.1]{gt} to place
primes at finitely many nonnegative indices in an arithmetic
progression. We can take all its primes beyond any fixed cutoff and
the step arbitrarily large and divisible by any fixed positive integer. Just
start with a sufficiently long increasing prime progression, omit an
initial segment and take every \(t\)-th term for a suitable multiple
\(t\). Keep at least two terms, so the initial term and step are
coprime.

First take \(d_u=a+Au\) prime, with \(A>H\). Take the primes larger
than \(H\), any center \(c\), and all \(|e_{u,k}-e_{v,k}|\) through
depth \(H\). Set
\[
 B_u=Av_u,\qquad h_{u,k}=kd_u-B_u=ka+Ae_{u,k}.
\]
For \(W_0=\prod_u d_u^2\), fix \(x_0\bmod W_0\) by
\(x_0\equiv B_u\pmod{d_u^2}\) for each \(u\). Whenever
\(x\equiv x_0\pmod{W_0}\), the \(k\)-th argument of the tail
starting at \((x-B_u)/d_u\) is
\[
 \frac{x-B_u}{d_u}+k=\frac{x+h_{u,k}}{d_u}.
\]
For \(1\le k\le H\), the quotient is \(k\bmod d_u\), hence prime
to \(d_u\). This gives exactly the first power required in
\eqref{eq:delete}. For early \(k\), equal values of \(e_{u,k}\)
give identical numerators, so the signed sum cancels their \(F\)-terms.

At retained positions the shifts \(h_{u,k}\) are all distinct.
Reduce modulo \(A\) to recover \(k\), then use distinctness of
\(e_{u,k}\). Moreover, for \(v\ne u\),
\[
 x+h_{u,k}\equiv A(e_{u,k}-e_{v,k})\not\equiv0\pmod{d_v}
\]
at these positions, by the cutoff and \((a,A)=1\). Thus no first
progression prime divides a retained quotient.

\subsection{Making the linear sums repeat}\label{sec:outer}

For test \(i\) we want a different \(x_i\) of the form
\((n-C_i)/q_i\), with \(q_i\) prime and \(n\) common to all tests.
For a shift \(h\), multiplying \(x_i+h\) by \(q_i\) gives
\(n+q_i h-C_i\). If \(q_i\nmid x_i+h\), this multiplication adds just
the known summand \(a_{d q_i}\) to \(G_d\), provided \(d\ne q_i\).
We therefore seek many coincidences of \(q_i h-C_i\) at early shifts
and none at retained shifts.

To continue the example, write \(q_2=q_1+\Delta\) and take
\(C_1=0,\ C_2=7\Delta\). At \(h=7\) both offsets equal \(7q_1\).
At \(h=14\) they differ by \(7\Delta\). The construction below
arranges enough such coincidences for many early shifts at once.

We give the projection argument of \cite[\S4]{pairs} to make explicit
the size of the resulting list. Write
\[
 \ell=10K,\qquad R=20(1+\max_{u,\,1\le k\le H}|e_{u,k}|).
\]
Use \(K\ell\) digit positions, \(\ell\) of each type \(j=1,\ldots,K\).
We want the projection \(hP_i-Q_i\) to pair different digits at
depth \(j\) and to separate them at later depths. A quadratic does
this by reflection. At a position of type \(j\) use the pairs
\[
 (z+R,\ jaz+Az^2),\qquad z\in\Z,\quad -R\le z\le R .
\]
Sum the pairs multiplied by successive powers of a common large radix
to obtain \((P_i,Q_i)\), one pair for each choice of digits. There are
\[
 D=(2R+1)^{K\ell},\qquad \log D=O(K^3\log K)
\]
choices. This bound depends on the rows, independently of the sizes
of the primes. We will pay a factor involving \(\log D\) in the tail
estimates.

Two digits at a position of type \(j\) contribute to \(hP_i-Q_i\)
values differing by
\[
 (z-z')\bigl(h-ja-A(z+z')\bigr).
\]
Thus the only possible partner for \(z\) is its reflection
\((h-ja)/A-z\). For early \(h=h_{u,k}\), each type-\(k\) position
pairs \(z\) with \(e_{u,k}-z\) whenever both are in range. At most \(|e_{u,k}|\)
digits lose their partners at the boundary and at most one is fixed.
There are consequently at most
\((2R+1+|e_{u,k}|+1)/2\le 3(2R+1)/4\) values per such position.
For retained \(h\), \(h-ja\) is nonzero modulo \(A\) for every type,
so each digit projection is injective. Choose the radix larger than
\(2R+1\) and all absolute differences of projected digits at retained
shifts. Successive reduction modulo the radix recovers all the digits
there. The \(P_i\) are distinct nonnegative integers, and
\begin{equation}\label{eq:proj}
\begin{aligned}
 \#\{hP_i-Q_i:1\le i\le D\}&\le D(3/4)^\ell &&(h\text{ early}),\\
 i\longmapsto hP_i-Q_i&\text{ is injective} &&(h\text{ retained}).
\end{aligned}
\end{equation}

Choose the second progression \(q_i=\alpha+\Delta P_i\) of primes.
Take \(\Delta\) divisible by \(W_0\), the center \(c\) if used, and
every prime up to \(D\). The last condition will let us avoid small
exceptional primes at all \(D\) chosen positions at once. Require
\(\Delta\) to exceed all \(|h-h'|\) through depth \(H\). Take the
\(q_i\) larger than the first primes, any center, \(sH\) and all
\(|h(P_i-P_j)-Q_i+Q_j|\) for retained \(h\). Put
\[
 C_i=\Delta Q_i,\qquad
 \rho_{i,h}=q_i h-C_i=\alpha h+\Delta(hP_i-Q_i).
\]
All retained \(\rho_{i,h}\) are distinct. Reduction modulo \(\Delta\)
identifies \(h\), then \eqref{eq:proj} identifies \(i\).

Use the Chinese remainder theorem to impose
\begin{equation}\label{eq:rows}
 n\equiv\alpha x_0\pmod{W_0},\qquad
 n\equiv C_i+q_i t_i\pmod{q_i^2}\quad(1\le i\le D),
\end{equation}
where \(t_i\bmod q_i\) avoids all \(-h_{u,k}\) through depth \(H\).
There are at most \(sH<q_i\) residues to avoid. Then
\(x_i=(n-C_i)/q_i\) is \(x_0\bmod W_0\) and \(t_i\bmod q_i\).
For sufficiently large \(n\), \(m_{iu}=(x_i-B_u)/d_u\) is a
nonnegative integer, with
\begin{equation}\label{eq:position}
 m_{iu}+k=\frac{x_i+h_{u,k}}{d_u}
         =\frac{n+\rho_{i,h_{u,k}}}{q_i d_u}.
\end{equation}
At retained positions no prime of either progression divides this
quotient. For \(q_i\) this follows from \(t_i\). For \(q_j\) with
\(j\ne i\), the numerator on the right is congruent modulo \(q_j\) to
\(\Delta(h(P_i-P_j)-Q_i+Q_j)\), nonzero by \eqref{eq:proj} and the
cutoff. The first progression was handled above.

\subsection{Choosing the half-integers in advance}\label{sec:bits}

Write \(I_i(n)=\sum_u\sigma_u T(m_{iu})\in\Z\) and let \(A_i(n)\)
be the part from depths \(1\) through \(K\). At these depths,
\eqref{eq:delete} and the second division give, for \(h=h_{u,k}\),
\begin{equation}\label{eq:linear}
 F(m_{iu}+k)=F(x_i+h)-a_{d_u}
             -G_{d_u}(n+\rho_{i,h})+a_{d_u q_i}.
\end{equation}
After summation the first term cancels, the second and fourth are
fixed, and the third requires only one integer for each distinct
\(\rho_{i,h}\) at fixed \(u,k\). We only need this integer modulo
\(b^K\), since its multiplier is \(-L\sigma_u b^{-k}\).
By \eqref{eq:proj} the vectors \((A_i(n)\bmod1)_{i=1}^D\) therefore
lie in a fixed list \(\Aset\) with
\[
 \log|\Aset|\le (K\log b)\,sK D(3/4)^{10K}=o(D),
\]
since \(12^{1/4}(3/4)^{10}<1\).

Write \(\dist{x}\) for distance to the nearest integer. We can fix
bits \(\xi_i\in\{0,1\}\) so that for \emph{every} admissible \(n\),
\begin{equation}\label{eq:far}
 \frac1D\sum_{i=1}^D\dist{A_i(n)+\xi_i/2}\ge\frac1{16}.
\end{equation}
Indeed, for a fixed list entry \(v\), in each coordinate designate one
bit with \(\dist{v_i+\xi_i/2}\ge1/4\). For independent fair bits the
number \(Y\) of designated choices has \(\E 2^{-Y}=(3/4)^D\).
The probability of \(Y<D/4\) is at most
\(\bigl(2^{1/4}\cdot 3/4\bigr)^D\). Multiplying by \(|\Aset|\) still gives less
than one for large \(K\). Fix a successful choice. Later congruences
may change which list entry occurs, but \eqref{eq:far} holds for
every entry.

\section{Realizing the choices}\label{sec:crt}

Use the row \(u=0\) at depth \(\kappa\) in each test. Its sign is
positive and its shift is \(h_*=\kappa a\). We call these \(D\)
positions the signals. Use Lemma~\ref{lem:marks} with
\[
 M=b^\kappa/(2L),\qquad N=sDH.
\]
Take \(K\) large enough that \(M\ge1\), and a cutoff above \(N\),
the primes of both progressions, any center and all absolute
differences of retained offsets \(\rho_{i,h}\). There are fewer
than \(N\) retained positions.

For \(p\in U_i\), \(i\ge1\), let \(\nu\in\{1,2\}\) be its assigned
exponent. If \(\xi_i=1\), impose
\[
 n\equiv-\rho_{i,h_*}+p^\nu\pmod{p^{\nu+1}}.
\]
Then \(p\) has exactly the desired exponent in the quotient
\eqref{eq:position} at signal \(i\). No other retained numerator
is divisible by \(p\), by the cutoff. If \(\xi_i=0\), choose a
residue modulo \(p\) missing the negatives of all retained offsets.
Requiring exactly one power when \(\nu=1\) matters here. With \(M\) marks of weight \(1\), for instance, square terms
of weight \(-1\) could erase their whole contribution.
If the center \(c\) is used, impose
\(n\equiv-\alpha h_*\pmod c\). It divides all signal quotients
because \(c\mid\Delta\). Its exponent is immaterial since in this
case \(a_c=a_{c^2}=0\).

It remains to exclude the primes in \(\Bset\) from the signals.
Ignore primes of the two progressions, already absent from every
retained quotient. For each remaining \(p\in\Bset\), prescribe one
residue for \(n\bmod p\) as follows.
\begin{itemize}
\item If \(p>N\), miss all retained positions.
\item If \(p\le N\), miss all \(D\) signals. For \(p>D\) there
are fewer than \(p\) forbidden residues. For \(p\le D\) all signal
offsets are \(\alpha h_*\bmod p\), since \(p\mid\Delta\).
\end{itemize}
Thus at ordinary retained positions only \(O(1)\) exceptional primes
can occur, by Lemma~\ref{lem:marks}. This is the benefit of selecting
marks with the same small neighbors.

The Chinese remainder theorem combines these conditions and
\eqref{eq:rows} into one progression for \(n\), say modulo \(W\).
We need no upper bound on the primes themselves. The number of
distinct prime factors satisfies
\[
 \omega(W)\le s+D+|U|+|\Bset|,\qquad
 \log(2+\omega(W))=O(K^3\log K)
\]
by Lemma~\ref{lem:marks} and the bound for \(\log D\). From here on
the constants may depend on \(b,L,C\) and the graph.

\section{How much can the other prime divisors change?}\label{sec:end}

We now show that on average the left side of \eqref{eq:far} is
small. For this we need a single set of \(n\)'s on which the
number of additional prime divisors has a controlled second moment
at every retained position. The same set must serve all \(D\) tests
since the lower bound concerns their average.

We use the common sample lemma \cite[Lemma~3]{pairs}. Given \(B\)
fixed integer affine functions \(w_j(k)\) and any fixed residue
class modulo \(W\), put \(J=\lceil10\log\log X\rceil\), with natural
logarithms. For every sufficiently large \(X\) there is a nonempty
subset of that class in \((X,2X]\) on which the uniform distribution
satisfies
\begin{equation}\label{eq:moment}
 \E(1+Z_{j,k})^2\ll(k+\log(2B))^2,\qquad
 Z_{j,k}=\#\{p\nmid W:p\mid n+w_j(k)\}
\end{equation}
for all \(1\le j\le B\), \(1\le k\le J\). The implicit constant is
absolute. The threshold for \(X\) may depend on the class and
functions. The lemma sieves out prime divisors in successive ranges,
excluding them at more depths as the primes get smaller, subject to
a bound on the proportion of excluded residues. For the blockwise inclusion--exclusion in
\cite[\S6]{pairs}, see Hooley \cite[(6)--(8)]{hooley} and the product
inequality of Ford and Halberstam \cite[Lemma~1]{ford}.

Fix \(K\) and all the preceding choices. Take \(B=sD\) functions
\(w_{iu}(k)=\rho_{i,h_{u,k}}\), affine in \(k\), and take \(X\)
large enough that \(J>H\) and \(0\le m_{iu}\le3X\). Write
\(P=\log(2sD)=O(K^3\log K)\) and \(Z=Z_{iu,k}\) at the position
under discussion. The primes outside \(W\) in the numerator of
\eqref{eq:position} are exactly those outside \(W\) in its quotient.

\paragraph{Retained positions.}
Away from the signals at most a bounded number of primes dividing
\(W\) occur, namely the possible center and small exceptional primes.
Hence \(|F(m_{iu}+k)|\ll(1+Z)^2\). At signal \(i\) the contribution
from the prescribed primes alone is \(\xi_i e_i\). Each of the \(Z\)
outside primes has \(O(\sqrt M)\) neighbors among the present marks,
by Lemma~\ref{lem:marks} and the exclusion of \(\Bset\). The primes
and squares outside \(W\), and pairs of two outside primes, cost
\(O((1+Z)^2)\) in total. Thus
\begin{equation}\label{eq:error}
 |F(m_{i0}+\kappa)-\xi_i e_i|
 \ll (1+Z)^2+\sqrt M\,Z .
\end{equation}
The last term occurs just once per test. This distinction is crucial
since \(s\) grows faster than \(2^{K/2}\).

\paragraph{Later positions.}
For \(H<k\le J\) we can count every prime of \(W\) and use
\(|F(m_{iu}+k)|\ll(1+\omega(W)+Z)^2\). Beyond \(J\) the elementary
growth bound for \(F\) makes the entire remaining contribution
per test at most
\[
 O\bigl(s b^{-J}((1+\log X)^2+(J+1)^2)\bigr)=o_{X\to\infty;K}(1).
\]
Indeed \(\log(3X+k)\ll 1+\log X+k\) and \(10\log 2>2\).

\paragraph{Putting the estimates together.}
By Lemma~\ref{lem:marks},
\(\dist{L b^{-\kappa}e_i-1/2}\ll b^{-\kappa}\sqrt M\) for either
sign of \(e_i\), since \(-1/2\) and \(1/2\) agree modulo \(1\).
Subtract the integer \(I_i(n)\) from \(A_i(n)+\xi_i/2\). Using
\eqref{eq:moment}, \(\E Z\ll k+P\), and \eqref{eq:error}, we get
uniformly in \(i\)
\begin{align*}
 \E\dist{A_i(n)+\xi_i/2}
 &\ll s b^{-K}(K+P)^2
       + b^{-\kappa}\sqrt M\,(\kappa+P)\\
 &\quad +s b^{-H}\bigl((1+\omega(W))^2+(H+P)^2\bigr)
       +o_{X\to\infty;K}(1).
\end{align*}
Here we summed geometric tails, using
\(\sum_{k>t} b^{-k}(k+P)^2\ll b^{-t}(t+P)^2\) for \(t\ge1\).
The first term covers all retained positions. The second covers the
extra error and rounding at the single signal, with no factor \(s\).

Average over \(i\) and first let \(X\) tend to infinity. Then let
\(K\) tend to infinity through multiples of four. The first term
vanishes since \(s b^{-K}\le(3/4)^{K/4}\), the second since
\(b^{-\kappa}\sqrt M=O(b^{-\kappa/2})\). The third vanishes because
\(\log(2+\omega(W))=O(K^3\log K)\) and \(H=K^6\).
This contradicts \eqref{eq:far}. Finite support gives a finite sum of
rationals, completing the proof of Theorem~\ref{thm:main}.\hfill\(\square\)

\section{Verification}

In the accompanying archive's \texttt{checks} directory,
\texttt{check\_signed.py} checks the residue example,
\eqref{eq:net} on \(62{,}500\) weighted graphs and
\eqref{eq:linear} in \(207{,}360\) coefficient comparisons.
\texttt{check\_projections.py} tests the counts in \eqref{eq:proj}.
\texttt{check\_congruences.py} extends the two-row example with
divisors \(7,13\) through depth four and checks the prescribed
powers at \(1{,}536\) retained positions. See \texttt{checks/README.md}
for the commands. The proof is independent of these calculations.

An independent AI audit on 12 December 2026 reviewed the mathematics
and exposition of that day's first draft, found no gap in the proofs
and reproduced the checks with separate code.

\end{document}